\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[margin=28mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,tikz}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\definecolor{sea}{HTML}{075D65}
\definecolor{clay}{HTML}{A84819}
\definecolor{ink}{HTML}{22343A}
\usepackage[colorlinks,allcolors=sea]{hyperref}
\hypersetup{pdflang={en},
 pdftitle={A divisibility rule for packing three to five disks in regular polygons of fixed area},
 pdfauthor={Fabien Stepho},
 pdfsubject={Packings of congruent disks in regular polygons and circles of equal area},
 pdfkeywords={disk packing, regular polygons, point separation, simultaneous approximation, Lean 4}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newcommand{\link}[2]{\href{#1}{\textit{#2}}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Pm}{\mathcal P_m}
\begin{document}
{\centering
 {\LARGE A divisibility rule for packing three to five disks\\[2pt]
  in regular polygons of fixed area\par}
 \vspace{7pt}
 {\large Fabien Stepho}\enspace\textperiodcentered\enspace
 Independent researcher, France\par
 {\small\href{https://orcid.org/0009-0006-6271-2275}{ORCID 0009-0006-6271-2275}
  \enspace\textperiodcentered\enspace
  \href{mailto:stepho.fabien.research@gmail.com}{stepho.fabien.research@gmail.com}\par
  2 January 2027\enspace\textperiodcentered\enspace
  \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}\par}}

\begin{abstract}
Pack $n$ congruent disks, as large as possible, in a regular $m$-gon and in
a circle of the same area. For $n=3,4,5$ we prove that the disks are strictly
larger in the polygon if $n$ divides $m$ and strictly smaller otherwise.
In particular, the equilateral triangle, the square and the regular pentagon
are the best regular containers for three, four and five disks.
When $n$ does not divide $m$, the best arrangement need not be regular.
We push the centers out to a closed curve around the polygon, parametrized
modulo $2\pi$. Two of the centers then have parameters at most $2\pi/n$ apart,
and we show that they are too close for the polygon to win.
The rule fails for two, six and seven disks, yet a polygon beats the circle for
every $n$ from two to seven exactly when its number of sides is a multiple of
60. For every $n\ge2$, some regular polygon beats the circle, and we determine
the largest relative gain in radius to leading order as $m\to\infty$. For
each~$N$, polygons beating the circle for all $2\le n\le N$ occur with bounded
gaps. For five disks we also
determine all optimal packings when $m\ge5$ and compare the radii for the four
nonzero residues of $m$ modulo five.
\end{abstract}

{\small\noindent\emph{Keywords.} Disk packing, regular polygons, point
separation, simultaneous approximation.\par
\noindent\emph{MSC 2020.} 52C15, 11J13, 68V20.\par}

\section{Introduction}\label{intro}

Mark the twelve hours on a clock face and join them to form a regular
dodecagon. Put three congruent disks inside and enlarge them together as far
as possible. Would a circle of the same area, slightly smaller than the clock
face, have allowed larger disks? It would not, and the dodecagon also wins
with four disks. With five it loses (Figure~\ref{fig:twelve}).

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1.77cm,y=1.77cm,line join=round]
\newcommand{\examplepacking}[7]{%
 \begin{scope}[shift={(#1,0)}]
  \draw[ink,semithick] (0:1) \foreach \i in {1,...,11} { -- ({30*\i}:1)} -- cycle;
  \foreach \x/\y in {#4}{
    \draw[#2,fill=#2!24] (\x,\y) circle[radius=#3];
    \draw[#2!75,densely dotted] (0,0)--(\x,\y);
    \fill[#2] (\x,\y) circle[radius=.02];}
  \node[font=\small] at (0,1.2) {#5};
  \node[font=\small] at (0,-1.22) {Dodecagon\enspace #6\%};
  \node[font=\small] at (0,-1.48) {Circle\enspace #7\%};
 \end{scope}}
\examplepacking{-2.75}{sea}{.45662586}{.5272661/0,-.2636331/.4566259,-.2636331/-.4566259}{3 disks}{\textbf{65.50}}{64.62}
\examplepacking{0}{sea}{.40824829}{.5773503/0,0/.5773503,-.5773503/0,0/-.5773503}{4 disks}{\textbf{69.81}}{68.63}
\examplepacking{2.75}{clay}{.36045722}{.6268272/0,.1923570/.5752853,-.4958047/.3604572,-.4958047/-.3604572,.1923570/-.5752853}{5 disks}{68.03}{\textbf{68.52}}
\end{tikzpicture}
\caption{Optimal packings in a regular dodecagon, and the largest fraction of
the area that the disks can cover in the dodecagon and in a circle of the same
area (not drawn). Three or four centers can all lie in the directions of
vertices. With five disks only one does.}\label{fig:twelve}
\end{figure}

Three or four equally spaced directions can all point at hours. Five cannot.
This suggests looking at whether $n$ divides the number of sides, but it does
not yet explain the loss, since nothing forces five centers to form a regular
pentagon. If they do, wherever the pentagon is placed, the disks cover at most
about $67.31\%$ of the dodecagon (Section~\ref{clockpentagon}). Deforming the pentagon raises this to
$68.03\%$ and closes more than half of the gap to the circle. Why does
deformation always fall short?

Let $R_{m,n}$ be the largest common radius of $n$ closed disks with pairwise
disjoint interiors in a regular $m$-gon of area $\pi$, $m\ge3$, and let
$\rho_n$ be the corresponding radius in the unit disk. Contact with the
boundary is allowed. Both maxima exist by compactness. The fraction of the
area covered is $n$ times the squared radius, so comparing fractions amounts
to comparing radii.

\begin{theorem}[Divisibility]\label{main}
For every integer $m\ge3$ and every $n\in\{3,4,5\}$,
\[
 R_{m,n}>\rho_n\quad\text{if }n\mid m,\qquad
 R_{m,n}<\rho_n\quad\text{if }n\nmid m.
\]
\end{theorem}

In particular, the equilateral triangle, the square and the regular pentagon are
the best regular containers of fixed area for three, four and five disks
(Corollary~\ref{container}).

Three numbers, \emph{one, one half and one third}, explain the comparison
when $m$ is large. Between its apothem and its circumradius, the boundary of
the polygon goes up and down once per side. Take this height as the unit.
Let $n$ be 3, 4 or 5, and measure the separation of $n$ centers by the
circumradius of the regular $n$-gon with sides of that length. If $n\mid m$, the
centers can lie on rays through vertices, and this radius uses the full height.
Otherwise, as we shall see, it uses at most about one half of it, however the
centers are placed. The circle of equal area lies at one third of the height. Since the
centers move in a smaller copy of the polygon, with ratio about $1-\rho_n$,
half the height is too little when $(1-\rho_n)/2<1/3$, that is, when
$\rho_n>1/3$, which holds for these three values of $n$. Section~\ref{rule}
turns the comparison into inequalities valid for every $m$. Two disks behave
differently. For odd $m$ they use about three quarters of the height, and the
polygon wins as soon as $m\ge5$.

The full height gives the best possible gain. It can be approached for any
number of disks, even though the rule itself stops at five.

\begin{theorem}\label{general}
For every integer $n\ge2$,
\[
 \limsup_{m\to\infty}\left(\frac m\pi\right)^2
 \left(\frac{R_{m,n}}{\rho_n}-1\right)=\frac13-\frac{\rho_n}{2}>0.
\]
A single strictly increasing sequence $(m_j)$ attains this limit for all $n$ simultaneously.
\end{theorem}

Consequently, for each $n\ge2$ some regular polygon is best among all regular
polygons and beats the circle (Corollary~\ref{best}). For each $N$, polygons
that beat the circle simultaneously for all $2\le n\le N$ occur with bounded
gaps (Corollary~\ref{gaps}). For $N=7$ they are exactly those whose number of
sides is a multiple of 60 (Corollary~\ref{sixty}).

Section~\ref{optima} returns to the deformed pentagon and finds the best one
in every regular polygon with $m\ge5$ sides. Section~\ref{expansion} compares
the four nonzero residues of $m$ modulo five as $m$ grows. Their exact order
for every $m$ is established in Appendix~\ref{ordering}, the only part of the
paper that relies on a computer calculation.

\subsection*{Related work}

\emph{The best regular container.} In OEIS entry A342843, Lu~\cite{oeis} asks
which regular polygon, or the circle, gives the greatest packing density for a
fixed number $n$ of disks. The entry lists the triangle, the square and the
pentagon for $n=3,4,5$ without giving a proof, and Corollary~\ref{container}
proves these three values. It also gives the exact densities for two disks
according to the parity of $m$, and states without proof that the optimal number
of sides satisfies $a(n)\le n$ for $n\ge3$. Since the entry assigns $a(n)=0$ to
the circle, this bound allows a circular optimum. Corollary~\ref{best} excludes
that possibility for $n\ge2$ without bounding the number of sides of an
optimizer. Erdenebaatar and Ninjbat~\cite{erdenebaatar} allow the shape of the
container to vary over all convex polygons with a prescribed number of sides and
give a lower bound on its area, sharp in several cases.

\emph{One polygon at a time.} Specht~\cite{pack} tabulates packings in regular
polygons, and Amore~\cite{amore} studies them numerically for up to sixteen
sides. Friedman~\cite{friedman} dates the five-disk arrangement in the hexagon to
1999. Proofs for many of the radii that Theorem~\ref{main} compares with the
circle were posted individually in late 2026. On MinMax Arena, a website that collects
proofs for a list of optimization problems, the user “59.27\%” treats the pairs
$(m,n)=(5,3)$, $(5,4)$, $(5,5)$, $(6,4)$, $(8,3)$ and $(8,4)$~\cite{mma}, and
NUE\_13 treats $(6,3)$~\cite{nue}. De Winter~\cite{winter} treats five disks in
the hexagon and the octagon by computer. Theorem~\ref{structure} covers both
cases independently of that computation. Hernandez~\cite{hernandez} gives
computer-assisted proofs of the largest radii, to more than 30 digits, for
$3\le n\le16$ and $5\le m\le17$, and proves uniqueness in many cases. For three disks, a
note in the PolyPack project~\cite{polypack} finds the exact optimum when
$3\mid m$ and, with computer assistance, for twelve other values of $m$ up to 20.
Two ideas used here also appear in the proofs on MinMax Arena, radial projection
to the boundary for $(5,5)$ and iteration of a concave map for $(5,4)$.

\emph{Walks with equal chords.} Budnitz~\cite{budnitz} gives geometric conditions
on a polygonal container under which a closed walk around the boundary with
equal chords, starting at a vertex, determines the largest radius. According to
Hernandez~\cite{hernandez}, they hold for four and five disks when
$5\le m\le17$. For five disks they hold for every $m\ge6$, as one checks with the
bounds $L=c^2D^2$ and $H=D^2$ in his Theorems~3 and~4, where $c=\cos(\pi/m)$ and
$D=2\sin(\pi/5)$. His theorem therefore already gives the value of $R_{m,5}$.
For eight disks in the hexagon, Fischetti~\cite{fischetti} reduces the problem to
seven chords and classifies the optimal packings. His argument follows the images
of the vertices under the step map and uses strict concavity between them. He
describes his preprint as generated by AI and unchecked. Section~\ref{optima} uses the same
walk and a similar argument to determine all optimal packings of five disks, and
their number, for every $m\ge5$.

\emph{Circular containers.} Graham~\cite{graham68} and Pirl~\cite{pirl} determined
the optimal packings in the circle for up to ten disks. Graham et
al.~\cite{graham} give numerical packings for up to 65 disks.

\emph{Nested and inscribed polygons.} Croft's problem asks for the largest
regular $n$-gon contained in a regular $m$-gon. Dilworth and Mane~\cite{croft}
solve the case $\gcd(m,n)>1$ and several coprime cases, and
Cynamon~\cite{cynamon} announces a solution for all pairs. Here the centers need
not form a regular polygon, which matters even for four points in a hexagon
(Section~\ref{sharp}). Adams et al.~\cite{adams} study equilateral stars
inscribed in regular polygons. For triangles and $m\ge6$ they show that a largest
one passes through a vertex. For stars with $2l+1$ points and $m\ge4l+2$ they obtain,
assuming a conjecture, the same count $m/\gcd(m,2l+1)$ of largest stars as in
Theorem~\ref{structure} for $2l+1=5$. These
five-pointed stars make two turns around the boundary, while the pentagons of
Section~\ref{optima} make one. An answer by Bogdanov~\cite{bogdanov} addresses the
conjecture, and the interpolation argument of Section~\ref{optima} draws on its
observation on chain concavity. Amore, Carrizalez and Zarate~\cite{echoes}
construct chains starting at vertices for packings with sixfold symmetry.

\emph{Polygons moving along curves.} Baillif~\cite{baillif} constructs curves
admitting an inscribed regular polygon of fixed side length at each point by
moving its center. Rochera~\cite{rochera} studies this motion, which includes the
polygonal Wankel trajectories of Molnár and Szirmai~\cite{wankel}.
Section~\ref{curve} uses such a motion, in which the center follows a circle, and
combines two frequencies when the inscribed polygon has to change shape. The same
pair of frequencies $1\pm m$ appears in Tabachnikov's study of bicycle
curves~\cite[Section~5]{tabachnikov}, which deforms a circle so that a moving
chord keeps its length to first order. There the parametrization by arclength fixes
the ratio of the two amplitudes. Here we choose it according to $n$ and use the curve to
enclose a polygon.

\section{From disks to separated points}\label{points}

Give the regular $m$-gon $\Pm$ circumradius one and a vertex at $(1,0)$. Put
\[
 h=\frac\pi m,\qquad c=\cos h,\qquad \delta=\tan^2\frac h2=\frac{1-c}{1+c},
 \qquad q=\sqrt{\frac{\sin2h}{2h}}.
\]
The apothem of $\Pm$ is $c$ and its area is $\pi q^2$. Hence the regular
$m$-gon of area $\pi$ has apothem $\eta_m=c/q=\sqrt{h\cot h}$.

\subsection{The usual reduction}

For $n\ge2$ define the maximum separation
\[
 d=d_{m,n}=\max_{(X_1,\ldots,X_n)\in\Pm^n}\;\min_{i<j}|X_i-X_j|.
\]
Disks of radius $r\le c$ fit in $\Pm$ exactly when their centers lie in the copy
of $\Pm$ scaled by $1-r/c$. Packing is therefore possible exactly when
$2r\le(1-r/c)d$ (see, for example,~\cite{graham,amore}). Solving for $r$ and
scaling to area $\pi$ gives
\begin{equation}\label{radius}
 R_{m,n}=\frac{\eta_m\,d}{2c+d}.
\end{equation}

\subsection{One third of the height}

We shall compare $\eta_m$ with polynomials in $\delta$. Since
$h=2\arctan\sqrt\delta$ and $\tan h=2\sqrt\delta/(1-\delta)$, we have
$\eta_m^2=(1-\delta)\arctan(\sqrt\delta)/\sqrt\delta$. The alternating series
of the arctangent and $0<\delta\le1/3$ give
\begin{equation}\label{third}
 \frac{1+c}2=\frac1{1+\delta}<\eta_m,\qquad
 \eta_m^2<1-\tfrac43\delta+\tfrac8{15}\delta^2
 <\bigl(1-\tfrac23\delta+\tfrac1{15}\delta^2\bigr)^2 .
\end{equation}
For the first inequality, $\eta_m^2>(1-\delta)(1-\delta/3)$ and
\[
 (1+\delta)^2(1-\delta)\left(1-\frac\delta3\right)
 =1+\frac\delta3\left(2-4\delta-2\delta^2+\delta^3\right)>1 .
\]
The last one follows from $\delta<1/2$. To first order
$\eta_m=1-2\delta/3$, while the apothem and circumradius of the polygon of
area $\pi$ are $\eta_m$ and $\eta_m/c=1+4\delta/3$. The unit circle thus
lies one third of the way up.

\subsection{Centers in the directions of vertices}

\begin{lemma}\label{directions}
Let $m\ge3$ and $n\ge2$, and write $\rho=\rho_n$. Then
\[
 \frac{R_{m,n}}\rho\le\frac{\eta_m}{\rho+(1-\rho)\cos h}.
\]
Let $0\le\varepsilon<1$. If some optimal packing of $n$ disks in the unit disk
has the direction of every nonzero center within an angle $\varepsilon h$ of
the direction of a vertex of $\Pm$, then
\[
 \frac{R_{m,n}}\rho\ge\frac{\eta_m}{\rho+(1-\rho)\cos((1-\varepsilon)h)} .
\]
In particular, if every nonzero center lies in the direction of a vertex,
then equality holds in the first bound and $R_{m,n}>\rho_n$.
\end{lemma}

\begin{proof}
If disks of radius $r$ fit in the polygon of area $\pi$, their centers lie in
the polygon of apothem $\eta_m-r$. The disks therefore fit in a circle of
radius $(\eta_m-r)/c+r$. Scaling gives $r\le\rho((\eta_m-r)/c+r)$, which is
the upper bound.

For the lower bound, start with the packing in the unit disk. The outward
normals to the sides bisect the angles between consecutive vertex directions,
so each normal $\nu$ makes an angle of at least $(1-\varepsilon)h$ with every
center direction. A point $Y$ of a disk with center $X$ satisfies
\[
 \nu\cdot Y\le\nu\cdot X+\rho\le(1-\rho)\cos((1-\varepsilon)h)+\rho,
\]
since $|X|\le1-\rho$. This also holds for $X=0$. Scaling the whole packing
about the origin until this bound becomes $\eta_m$ preserves disjoint
interiors and gives the claim.

Finally, two centers in the unit disk are at least $2\rho$ and at most
$2(1-\rho)$ apart, so $\rho\le1/2$. If $\varepsilon=0$, then~\eqref{third}
gives $\rho+(1-\rho)c\le(1+c)/2<\eta_m$.
\end{proof}

For a single disk $R_{m,1}=\eta_m<1=\rho_1$, since $\tan h>h$. For two disks
the polygon wins whether or not $m$ is even, except for the triangle.

\begin{proposition}\label{two}
We have $R_{3,2}<\rho_2=1/2$ and $R_{m,2}>1/2$ for every $m\ge4$.
\end{proposition}

\begin{proof}
Two centers at $(\pm1/2,0)$ show that $\rho_2=1/2$. For even $m$ they lie in
the directions of vertices, and Lemma~\ref{directions} applies. For odd $m$
the diameter of $\Pm$ is $2\cos(h/2)$, attained at two vertices. This gives
$R_{3,2}=\sqrt3\,\eta_3/(1+\sqrt3)<0.494$. For odd $m\ge5$,
\eqref{radius} gives $R_{m,2}=\eta_m/(1+z)$ with
\[
 z=\frac c{\cos(h/2)}=\frac{1-\delta}{\sqrt{1+\delta}}
 \le(1-\delta)\left(1-\frac\delta2+\frac{3\delta^2}8\right)
 \le1-\frac{3\delta}2+\frac{7\delta^2}8 .
\]
Here $\delta\le\tan^2(\pi/10)<0.106$. Using
$\eta_m^2>(1-\delta)(1-\delta/3)$, we find
\[
 \eta_m^2-\frac{(1+z)^2}4
 >\frac\delta6-\frac{53}{48}\delta^2+\frac{21}{32}\delta^3-\frac{49}{256}\delta^4>0.
 \qedhere
\]
\end{proof}

Lu's density formulas~\cite{oeis} for two disks follow in the same way.

\subsection{Three to five points in the unit disk}\label{criterion}

Let $n\in\{3,4,5\}$ and put $s=\sin(\pi/n)$, $D=2s$. Here $D>1$. If the
directions of two points of the unit disk differ by at most $2\pi/n$, then
\begin{equation}\label{corner}
 \text{their distance is at most }D .
\end{equation}
Indeed, for a fixed angle the squared distance is strictly convex in each
radius. Its maximum for radii in $[0,1]$ occurs at a corner and is at most
$\max(1,D^2)$. Equality requires radii one and an angle of exactly $2\pi/n$.
Among $n$ points different from the origin, two consecutive directions differ
by at most $2\pi/n$, and a point at the origin is at distance at most $1<D$
from the others. Hence the maximum separation of $n$ points in the unit disk is
$D$, attained only by the inscribed regular $n$-gons. Scaling as above gives
$\rho_n=s/(1+s)$. In terms of $d$, \eqref{radius} becomes
\begin{equation}\label{ratio}
 \frac{R_{m,n}}{\rho_n}=\frac{\eta_m}{\rho_n+(1-\rho_n)\,cD/d} .
\end{equation}

The incircle and circumcircle of $\Pm$ give $cD\le d\le D$. To make the
explanation in the introduction precise, let $\theta=(d/D-c)/(1-c)\in[0,1]$ be
the fraction of the height that the centers use. Expanding~\eqref{ratio} gives
\begin{equation}\label{height}
 \frac{R_{m,n}}{\rho_n}-1
 =\bigl((1-\rho_n)\theta-\tfrac13\bigr)(1-c)+O(h^4).
\end{equation}

\section{The divisibility rule}\label{rule}

If $n\in\{3,4,5\}$ divides $m$, the $n$ centers of the optimal circular packing
can be placed in the directions of vertices, and Lemma~\ref{directions} gives
$R_{m,n}>\rho_n$. From now on $n\in\{3,4,5\}$ and $n\nmid m$.

In the unit disk, the bound on the separation came from two facts. The $n$
points share one full turn, so two of them are at most $2\pi/n$ apart, and a
smaller angle on the circle never gives a longer chord. The polygon is not
round, but we can keep both facts if we push the points outwards to a suitable
closed curve instead of a circle. We need a curve which surrounds a copy of
the polygon, on which a step of $2\pi/n$ in the parameter gives a chord close
to $D$, and on which shortening a step does not lengthen its chord.

\subsection{A polygon turning inside a curve}\label{curve}

Put $\alpha=\pi/n$. Suppose first that $n$ divides $m+1$ or $m-1$, and let
$\ell=1\pm m$ be the corresponding multiple of $n$. For a small $b>0$ consider
\[
 z(t)=e^{it}+b\,e^{i\ell t}.
\]
The points $z(t+2j\alpha)$, $0\le j<n$, are the vertices of a regular $n$-gon
of circumradius one, whose center $b\,e^{i\ell t}$ does not depend on $j$. As $t$
increases, this $n$-gon turns while its center runs around a small circle, and
all its vertices trace the same curve (Figure~\ref{fig:rotor}). Every chord
with step $2\alpha$ has length exactly $D$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[line join=round,line cap=round,font=\small]
\definecolor{frame}{HTML}{5F6B73}
\begin{scope}[x=2.16cm,y=2.16cm]
 \def\amp{0.07179677}
 \draw[fill=frame!15,draw=frame,semithick]
  (0:{1+\amp}) \foreach \i in {60,120,...,300} {-- (\i:{1+\amp})} -- cycle;
 \draw[sea,thick] plot[domain=0:360,samples=241,variable=\t]
   ({cos(\t)+\amp*cos(5*\t)},{sin(\t)-\amp*sin(5*\t)}) -- cycle;
 \draw[fill=clay!18,fill opacity=.8,draw=clay,thick]
   ({1+\amp},0) \foreach \i in {72,144,216,288} {-- ({\amp+cos(\i)},{sin(\i)})} -- cycle;
 \draw[frame,densely dashed] (0,0) circle[radius=.1551cm];
 \fill[clay] (\amp,0) circle (1.25pt);
 \foreach \i in {0,72,...,288}
   \fill[clay] ({\amp+cos(\i)},{sin(\i)}) circle (1.65pt);
 \node at (0,-1.17) {$m=6,\ n=5$};
\end{scope}
\begin{scope}[shift={(3.35cm,-1.72cm)},x=2.85cm,y=3.25cm]
 \foreach \j in {0,1}{
   \path[fill=frame!15] (\j,0) -- plot[domain=0:1,samples=61,variable=\x]
      ({\j+\x},{(2*\x-1)^2}) -- ({\j+1},0) -- cycle;
   \draw[frame,semithick] plot[domain=0:1,samples=61,variable=\x]
      ({\j+\x},{(2*\x-1)^2});}
 \draw[sea,thick] plot[domain=0:2,samples=121,variable=\x]
     (\x,{(1+cos(360*\x))/2});
 \draw[frame] (0,0) -- (2,0);
 \draw[ink,thin] (0,1) -- (2,1) node[right=3pt] {$1$};
 \draw[clay,dashed,semithick] (0,.5) -- (2,.5) node[right=3pt] {$1/2$};
 \draw[frame,densely dotted,thick] (0,{1/3}) -- (2,{1/3}) node[right=3pt] {$1/3$};
 \foreach \x in {0,1,2} \node[below] at (\x,0) {$\x$};
 \node at (1,-.225) {Position in edge units};
\end{scope}
\end{tikzpicture}
\caption{Left, a regular pentagon turns with its five vertices on a six-lobed
curve that surrounds the hexagon (gray). Its center runs around the dashed
circle. Right, the limiting heights above two edges, scaled from zero at the
apothem to one at a vertex, for the polygon (gray) and for the curve with
$b=\delta$, the amplitude drawn on the left. At position $u\in[0,1]$ on an edge
they are $(2u-1)^2$ and $\cos^2(\pi u)$, with means $1/3$ and $1/2$.}\label{fig:rotor}
\end{figure}

For the remaining residues neither $m+1$ nor $m-1$ is a multiple of $n$.
We then use both frequencies and let the moving $n$-gon change shape slightly.
To treat all cases together, put
\[
 \kappa=\tan\alpha\,\cot(m\alpha),\qquad \lambda_\pm=\frac{1\mp\kappa}2 .
\]
Since $n\nmid m$, the distance from $m\alpha$ to $\pi\Z$ is at least $\alpha$.
Hence $|\kappa|\le1$, and the weights $\lambda_\pm$ are nonnegative with sum
one. For $b>0$ define
\begin{equation}\label{z}
 z(t)=e^{it}+b\lambda_+e^{i(1+m)t}+b\lambda_-e^{i(1-m)t}.
\end{equation}
When $\kappa=\pm1$ one weight vanishes and this is the motion above. In the
rotating frame whose real axis points along $ie^{it}$, half the chord between
the parameters $t-\sigma$ and $t+\sigma$ is
\begin{equation}\label{chord}
\begin{aligned}
 w_t(\sigma)&=\frac{z(t+\sigma)-z(t-\sigma)}{2ie^{it}}\\
 &=\sin\sigma+b\lambda_+\sin((m+1)\sigma)e^{imt}
 -b\lambda_-\sin((m-1)\sigma)e^{-imt}.
\end{aligned}
\end{equation}
The weights are chosen so that the two corrections balance at $\sigma=\alpha$.
Since $\cos(m\alpha)\sin\alpha=\kappa\sin(m\alpha)\cos\alpha$,
\[
 \lambda_+\sin((m+1)\alpha)=\lambda_-\sin((m-1)\alpha)=\tfrac12 s\chi,
 \qquad \chi=(1-\kappa^2)\sin(m\alpha)\cot\alpha .
\]
Therefore
\begin{equation}\label{fullstep}
 w_t(\alpha)=s\,(1+ib\chi\sin mt),\qquad
 s\le|w_t(\alpha)|\le sW,\quad W=\sqrt{1+\chi^2b^2}.
\end{equation}
The correction is perpendicular to the original chord and lengthens it only
to second order in $b$. If $m\equiv\pm1\pmod n$, then $\chi=0$. Otherwise
$|\chi|=1$ for $n=4$, and $|\chi|=\sqrt5-1$ for $n=5$.

\subsection{Two of the points are close}\label{close}

The next lemma needs an upper bound on the amplitude $b$. It ensures that
shortening a step about its midpoint does not lengthen its chord.

\begin{lemma}\label{curvebound}
Let $m\ge4$, $n\in\{3,4,5\}$ and $n\nmid m$. If $0<b\le\delta$ and
\begin{equation}\label{amplitude}
 b\left(\frac{m-\kappa}{\cos\alpha}+|\chi|\right)\le1,
\end{equation}
then $\displaystyle\frac{d_{m,n}}D\le\frac{\sqrt{1+\chi^2b^2}}{1+b}$.
\end{lemma}

\begin{proof}
Let $K=(1+b)\Pm$, a polygon of circumradius $1+b$ and apothem $(1+b)c$.

\emph{The curve never enters the interior of $K$.} Put $t=h+\tau$ with
$|\tau|\le h$. Since $e^{\pm imh}=-1$, the projection of $z(t)$ onto the normal
$e^{ih}$ to the first edge is
\[
 \cos\tau-b\lambda_+\cos((m+1)\tau)-b\lambda_-\cos((m-1)\tau).
\]
Let $k=m\pm1$. We claim that $1-\cos\tau\le\delta(1-\cos k\tau)$, that is,
$\sin(kx)/\sin x\ge\cot(h/2)$ for $x=|\tau|/2\in(0,h/2]$. This ratio decreases with $x$,
because $u\cot u$ decreases on $(0,\pi)$ and $kx<\pi$. At $x=h/2$ it equals
$\cot(h/2)$. This proves the claim. The expression
$\cos\tau-b\cos k\tau-(1+b)c$ is affine in $b$. It is nonnegative at $b=0$, and
at $b=\delta$ by the claim, since $(1+\delta)c=1-\delta$. Averaging over the two
values of $k$ with weights $\lambda_\pm$ shows that the projection is at least
$(1+b)c$. The identity $z(t+2h)=e^{2ih}z(t)$ covers the other edges.

\emph{Shortening a step does not lengthen its chord.} We fix the midpoint $t$ and
show that $|w_t(\sigma)|\le|w_t(\alpha)|$ for $0\le\sigma\le\alpha$.
Put $y=s-\sin\sigma\in[0,s]$. Then
$y=2\cos\frac{\alpha+\sigma}2\sin\frac{\alpha-\sigma}2
\ge2\cos\alpha\sin\frac{\alpha-\sigma}2$. For every integer $k\ge1$,
\[
 |\sin k\alpha-\sin k\sigma|\le2\left|\sin\tfrac{k(\alpha-\sigma)}2\right|
 \le2k\sin\tfrac{\alpha-\sigma}2\le\frac{ky}{\cos\alpha}.
\]
Since $(m+1)\lambda_++(m-1)\lambda_-=m-\kappa$, \eqref{chord} gives
$w_t(\sigma)=w_t(\alpha)-y+e$ with $|e|\le b(m-\kappa)y/\cos\alpha$.
By~\eqref{fullstep} we have $w_t(\alpha)=s+iB$ with $|B|\le sb|\chi|$, and
\[
 |w_t(\alpha)-y|
 =\left|\left(1-\frac ys\right)w_t(\alpha)+\frac ys\,iB\right|
 \le|w_t(\alpha)|-y+b|\chi|y,
\]
because $|w_t(\alpha)|\ge s$. Adding the bound for $e$ and using
\eqref{amplitude} gives the claim.

\emph{Conclusion.} Take $n$ points in $K$. Note that
$1+b\le1+\tan^2(\pi/8)<1.172<D$. If two of the points are at distance at most
$1+b$, their distance is less than $DW$. Otherwise push the points outwards
along rays from the origin, one at a time, until they reach the curve. Since
$|z(t)-e^{it}|\le b<1$, the curve winds once around the origin. It meets every
ray from the origin, and by the first step it does so outside the interior of $K$. Pushing a point $X$ outwards
increases its distance to every other point $Y$, since all norms are at most
$1+b$ and
\[
 2X\cdot(X-Y)=|X|^2+|X-Y|^2-|Y|^2>0 .
\]
We obtain $n$ distinct points $z(t_1),\ldots,z(t_n)$ with
$t_1<\cdots<t_n<t_1+2\pi$. The $n$ cyclic gaps between these parameters add up
to one turn, so one of them is at most $2\alpha=2\pi/n$. By the second step and
\eqref{fullstep}, the two corresponding points are at distance at most
$2sW=DW$. This also bounds the original distance. Thus $(1+b)d\le DW$.
\end{proof}

\subsection{Comparison with the circle}

\begin{proof}[Proof of Theorem~\ref{main} when $n\nmid m$]
Three small cases do not need the curve. Joining the center of the triangle to
the midpoints of its sides cuts it into three quadrilaterals of diameter one.
Hence $d_{3,4}\le1$. Cutting the triangle or the square into four half-scale
copies gives $d_{3,5}\le\sqrt3/2$ and $d_{4,5}\le1$. By~\eqref{radius},
\[
 R_{3,4}<0.389<0.414<\rho_4,\quad
 R_{3,5}<0.361<0.370<\rho_5,\quad
 R_{4,5}<0.3671<0.3701<\rho_5 .
\]

In the other cases take $b=\delta$, except $b=1/6$ for $(m,n)=(4,3)$ and
$b=1/12$ for $(m,n)=(5,3)$. In these two exceptions $m-\kappa$ equals $3$ and
$6$, and $\chi=0$, so~\eqref{amplitude} is an equality. Moreover $b<\delta$.
Otherwise $m-\kappa\le m+1$, and both $\delta$ and $(m+1)\delta$ decrease
with $m$. The left side of~\eqref{amplitude} is then at most $0.84$ for
$n=3$, $m\ge7$, at most $0.90$ for $n=4$, $m\ge5$ (with $\chi=0$ when $m=5$), and
at most $0.72$ for $n=5$, $m\ge6$. Lemma~\ref{curvebound} applies and, by~\eqref{ratio},
\[
 \frac{R_{m,n}}{\rho}\le\frac{\eta_m}{\rho+(1-\rho)(1+b)c/W},
 \qquad \rho=\rho_n .
\]

For $(4,3)$ and $(5,3)$ the denominator exceeds $0.906$ and $0.933$, while
$\eta_4<0.887$ and $\eta_5<0.930$. In the remaining cases $(1+b)c=1-\delta$,
and since $1/W\ge1-\chi^2\delta^2/2$ the denominator is at least
\[
 1-(1-\rho)\delta-\tfrac12(1-\rho)\chi^2\delta^2 .
\]
By~\eqref{third} we have $\eta_m<1-\frac23\delta+\frac1{15}\delta^2$.
As $1-\rho<2/3$, it suffices that
\begin{equation}\label{final}
 \rho_n-\frac13>\left(\frac1{15}+\frac{\chi^2}3\right)\delta .
\end{equation}
The left side is at least $\rho_5-\frac13>0.036$. The right side is at most
$0.008$ if $\chi=0$, where $m\ge5$. It is at most $0.029$ if $n=4$ and
$m\equiv2\pmod4$, where $m\ge6$, and at most $0.032$ if $n=5$ and
$m\equiv\pm2\pmod5$, where $m\ge7$.
\end{proof}

To leading order, \eqref{final} compares $\rho_n$ with $1/3$. This is the
comparison of one half with one third from the introduction.

The theorem also settles which regular container is best for three, four and
five disks.

\begin{corollary}\label{container}
Let $n\in\{3,4,5\}$. Among regular polygons of fixed area, the regular $n$-gon
holds the largest $n$ congruent disks, and it is the only one. That is,
$R_{m,n}<R_{n,n}$ for every $m\ge3$ with $m\ne n$.
\end{corollary}

\begin{proof}
For $m=n$ equality holds in the first bound of Lemma~\ref{directions}. This gives
$R_{n,n}/\rho_n>1.057$ in the three cases. If $m\le5$ and $m\ne n$, then
$n\nmid m$ and $R_{m,n}<\rho_n$ by Theorem~\ref{main}. Let $m\ge6$. Then
$\delta\le\tan^2(\pi/12)<0.072$. Since $1-\rho_n<2/3$ and
$1-c=2\delta/(1+\delta)$, the same lemma and~\eqref{third} give
\[
 \frac{R_{m,n}}{\rho_n}
 <\frac{(1+\delta)\left(1-\frac23\delta+\frac1{15}\delta^2\right)}{1-\frac13\delta}
 <\frac{1+\frac13\delta}{1-\frac13\delta}<1.05 .\qedhere
\]
\end{proof}

\subsection{The factor one half}\label{sharp}

With $b=\delta$, Lemma~\ref{curvebound} reads $d/D\le\frac{1+c}2+O(h^4)$, so the
centers use at most the fraction $\theta\le\frac12+O(h^2)$ of the height. This
is attained when $n=4$ and $m\equiv2\pmod4$. The points $(\pm1,0)$ are then
vertices and $(0,\pm c)$ are midpoints of edges. The rhombus they form has side
$\sqrt{1+c^2}$ and diagonals $2$ and $2c$, both longer since $m\ge6$. As
$\chi^2=1$, this equals the bound of Lemma~\ref{curvebound}, and
\[
 d_{m,4}=\sqrt{1+c^2}=D\,\frac{\sqrt{1+\delta^2}}{1+\delta}.
\]
In the hexagon the separation is $\sqrt7/2\approx1.323$, whereas the largest
square has side $3-\sqrt3\approx1.268$
by~\cite[Theorem~4.5 and Eq.~(3.1)]{croft}. For four disks in a hexagon,
Friedman~\cite{friedman} credits Shahriar Manzoor with the rhombus and Kunda
Shi with the proof of optimality. For five disks and $5\nmid m$ the fraction
used is smaller and tends to $9/25$ (Theorem~\ref{cubic}).

\section{Two to seven disks}\label{limits}

The rule fails for two disks by Proposition~\ref{two}. It also fails at six,
where the two leading terms in the comparison balance. Six points in the unit
disk have separation at most one, by the argument of Section~\ref{criterion}
with an angle of $60^\circ$, and the regular hexagon attains it. Thus
$\rho_6=1/3$ and $(1-\rho_6)/2=1/3$. The optimal ring of six disks leaves room
for a seventh of the same radius in the middle, so $\rho_7=1/3$ as well.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1.66cm,y=1.66cm,line join=round]
\newcommand{\casesketch}[7]{
 \begin{scope}[shift={(#1,0)}]
  \draw[ink,semithick] (#3:#4) \foreach \i in {1,...,#2}
      { -- ({#3+360*\i/#2}:#4)} -- cycle;
  \foreach \x/\y in {#6}{
   \draw[sea,fill=sea!22] (\x,\y) circle[radius=#5];
   \fill[sea] (\x,\y) circle[radius=.018];}
  \node[font=\small] at (0,-1.25) {$m=#2,\ n=#7$};
 \end{scope}}
\casesketch{-2.88}{5}{0}{1}{.43715270}{.45964955/0,-.37186430/.27017523}{2}
\begin{scope}[shift={(0,-.27)},scale=1.15]
 \draw[ink,semithick] (90:1)--(210:1)--(330:1)--cycle;
 \foreach \x/\y in {0/.53589838,-.23205081/.13397460,.23205081/.13397460,
                    -.46410162/-.26794919,0/-.26794919,.46410162/-.26794919}{
   \draw[sea,fill=sea!22] (\x,\y) circle[radius=.23205081];
   \fill[sea] (\x,\y) circle[radius=.016];}
\end{scope}
\node[font=\small] at (0,-1.25) {$m=3,\ n=6$};
\casesketch{2.88}{12}{0}{1}{.32945931}{0/0,.65891862/0,-.65891862/0,
 .32945931/.57064027,-.32945931/.57064027,.32945931/-.57064027,-.32945931/-.57064027}{7}
\end{tikzpicture}
\caption{Three packings with $R_{m,n}>\rho_n$ although $n$ does not divide $m$.
The drawings are on separate scales.}\label{fig:limits}
\end{figure}

A triangle already beats the circle for six disks. Put their centers at the
vertices and edge midpoints of an equilateral triangle of side four. Moving
each edge outwards by one gives a triangle of side $4+2\sqrt3$ and area
$12+7\sqrt3<9\pi$ that contains six unit disks, while the smallest circle has
radius three. Hence $R_{3,6}>\rho_6$, consistent with Lu's entry~\cite{oeis}.
If $6\mid m$, the six outer centers can lie on rays through vertices and
Lemma~\ref{directions} gives $R_{m,6}>\rho_6$ and $R_{m,7}>\rho_7$. This
includes the dodecagon and infinitely many other $m$ not divisible by seven.

\begin{corollary}\label{sixty}
For $m\ge3$,
\[
 R_{m,n}>\rho_n\quad\text{for every }2\le n\le7
 \qquad\Longleftrightarrow\qquad 60\mid m.
\]
Every block of $60$ consecutive integers $m\ge3$ contains such an $m$, and $60$
is the least block length with this property.
\end{corollary}

\begin{proof}
By Theorem~\ref{main}, the polygon wins for $n=3,4,5$ exactly when $m$ is
divisible by $\operatorname{lcm}(3,4,5)=60$. Such an $m$ also wins for $n=2$
by Proposition~\ref{two} and for $n=6,7$ as just shown. The 59 integers from
61 to 119 contain no multiple of 60.
\end{proof}

\section{Any number of disks}\label{generalproof}

For general $n$ we do not know the optimal packings in the circle. We only use
that they exist. By Lemma~\ref{directions} it is enough to find polygons whose
vertices lie close to all center directions at once.

\subsection{Simultaneous approximation}\label{returns}

We need integers $m$ for which each of finitely many real numbers
$\vartheta_i$ satisfies $\operatorname{dist}(m\vartheta_i,\Z)<1/Q$.
These integers form a Bohr neighborhood of zero in $\Z$, hence
have bounded gaps~\cite{bohr}. We give the short pigeonhole argument,
in the spirit of Dirichlet's simultaneous approximation theorem~\cite{schmidt},
to show how the bound depends on the directions and on $Q$.

Fix integers $N\ge2$ and $Q\ge3$. For each $n$ from 2 to $N$, choose an
optimal packing in the unit disk. Collect all nonzero center directions,
measured in full turns, as $\vartheta_1,\ldots,\vartheta_p$. Partition $[0,1)^p$
into $Q^p$ cubes of side $1/Q$. For each cube visited by the sequence
$x_k=(\{k\vartheta_i\})_{i=1}^p$, $k\ge0$, record the index of its first visit.
Here $\{x\}$ denotes the fractional part of $x$. Let $J$ be the largest
recorded index.

For any integer $M\ge3$, let $\ell$ be the index recorded for the cube
containing $x_{M+J}$. Then $m=M+J-\ell$ lies in $[M,M+J]$ and each
$m\vartheta_i$ is within $1/Q$ of an integer. With a vertex at angle zero, all
directions are therefore within $2\pi/(mQ)=2h/Q$ of vertex directions.
The lower bound in Lemma~\ref{directions} holds for all $2\le n\le N$ with
$\varepsilon=2/Q$.

\begin{proof}[Proof of Theorem~\ref{general}]
Uniformly for $0\le u\le1$ and $0\le\rho\le1/2$,
\[
 \frac{\eta_m}{\rho+(1-\rho)\cos(uh)}
 =1+\left(\frac{(1-\rho)u^2}{2}-\frac16\right)h^2+O(h^4).
\]
At stage $j\ge3$, take $N=Q=j$, with $M=3$ initially and $M=m_{j-1}+1$
thereafter. This gives a strictly increasing sequence $(m_j)$. For fixed $n$
and $j\ge n$, the two bounds of Lemma~\ref{directions} correspond to $u=1-2/j$
and $u=1$. Subtracting one and dividing by $h^2$ gives the same limit
$1/3-\rho/2\ge1/12$. The upper bound holds for every $m$.
\end{proof}

\subsection{A best polygon and bounded gaps}

\begin{corollary}\label{best}
For every $n\ge2$, the maximum of $R_{m,n}$ over integers $m\ge3$
is attained and strictly exceeds $\rho_n$.
\end{corollary}

\begin{proof}
Theorem~\ref{general} gives an $m_0$ such that $R_{m_0,n}>\rho_n$. The upper
bound in Lemma~\ref{directions} tends to 1, so only finitely many $m$ satisfy
$R_{m,n}\ge R_{m_0,n}$.
\end{proof}

\begin{corollary}\label{gaps}
For every integer $N\ge2$ there is an integer $B_N\ge1$ such that every block
of $B_N$ consecutive integers starting at some $M\ge3$ contains an $m$ with
$R_{m,n}>\rho_n$ for all $2\le n\le N$.
\end{corollary}

\begin{proof}
Fix $Q=12$. At $u=5/6$ the coefficient of $h^2$ above is at least
$(5/6)^2/4-1/6=1/144>0$. Hence there is an integer $M_0\ge3$ such that the
lower bound in Lemma~\ref{directions} with $\varepsilon=1/6$ exceeds 1 for all
$2\le n\le N$ whenever $m\ge M_0$. For any $M\ge3$, start the construction at
$M+M_0$. It gives a suitable $m$ in $[M,M+M_0+J]$, so we may take
$B_N=M_0+J+1$.
\end{proof}

\section{The best pentagon}\label{optima}

We return to five disks, with $s=\sin(\pi/5)$ and $D=2s$, and determine how far
deformation can go. The construction is the walk with equal chords from a
vertex used by Budnitz~\cite{budnitz}, whose work already gives the largest
separation. We learned of it after completing the proof below, which also
describes all optimal packings.

\begin{theorem}\label{structure}
For $m\ge5$, the centers of every optimal packing of five disks form an
equilateral pentagon inscribed in the inset polygon at distance $R_{m,5}$ from
the sides. All five centers are vertices of the inset polygon if $5\mid m$, and
exactly one of them is a vertex otherwise. There are exactly $m/\gcd(m,5)$
unordered optima in a fixed container, all related by rotations of the polygon.
\end{theorem}

By the scaling in Section~\ref{points} it suffices to classify the sets of five
points of $\Pm$ with separation $d=d_{m,5}$. If $5\mid m$, equality
in~\eqref{corner} forces a regular pentagon of vertices. The $m$ choices of
first vertex count each packing five times. Assume henceforth that $m\ge6$ and
$5\nmid m$.

\subsection{Stepping with a compass}

\begin{lemma}\label{arc}
On an arc $AB$ of the boundary of $\Pm$ contained in at most $m/2$ consecutive
edges, shortening the arc at either end strictly shortens its chord.
\end{lemma}

\begin{proof}
For each vertex $Y$ interior to the arc we have $(A-Y)\cdot(B-Y)\le0$.
By bilinearity, it suffices to replace $A,B$ by endpoints of the first and last
edges. If either coincides with $Y$ the product vanishes. Otherwise the
inscribed angle at $Y$ intercepts at least a semicircle. The disk with
diameter $AB$ therefore contains the whole arc by convexity. Only $B$ in this
disk is at distance $|A-B|$ from $A$, and conversely.
\end{proof}

Let $\gamma(x)$ be the boundary point at arclength $x$, in units of one edge,
with $\gamma(i)=V_i$ the vertex of polar angle $2ih$ for $i\in\Z$. For
$x\in[i,i+1)$ put $E(x)=i+\lfloor m/2\rfloor$. By Lemma~\ref{arc} the distance
$|\gamma(y)-\gamma(x)|$ increases strictly with $y\in[x,E(x)]$. Its final value
is at least
\[
 |V_{E(x)}-V_{i+1}|=2\sin\bigl((\lfloor m/2\rfloor-1)h\bigr)>D,
\]
since the angle is $\frac\pi2-h\ge\frac\pi3$ for even $m$ and
$\frac\pi2-\frac{3h}2\ge\frac{2\pi}7$ for odd $m\ge7$. For $0\le r\le D$
let $\Phi_r(x)$ be the unique $y\in[x,E(x))$ with $|\gamma(y)-\gamma(x)|=r$.
This is the next point reached by a compass of opening $r$. It has the
following properties.
\begin{itemize}
\item $\Phi_r(x+1)=\Phi_r(x)+1$, and $\Phi_r(x)$ is continuous in $(x,r)$ and
strictly increasing in $r$.
\item For $r>0$ it is strictly increasing in $x$. Let $x<x'$. If
$x'\ge\Phi_r(x)$, then $\Phi_r(x')>x'\ge\Phi_r(x)$. Otherwise
Lemma~\ref{arc} makes the chord from $x'$ to $\Phi_r(x)$ shorter than $r$, so
$\Phi_r(x')>\Phi_r(x)$.
\end{itemize}
Continuity holds because any limit of such points solves the same equation in
$[x,E(x)]$.

If five boundary points have pairwise distances at least $r>0$, lift them
to $t_0<\cdots<t_4<t_5=t_0+m$. Then $t_{j+1}\ge\Phi_r(t_j)$ for every $j$, hence
\begin{equation}\label{close5}
 \Phi_r^5(t_0)\le t_0+m ,
\end{equation}
where the exponent denotes iteration.

Start at the vertex $V_0$. We have $\Phi_0^5(0)=0$. By~\eqref{corner}, a chord
of length $D$ is seen from the origin under an angle of at least $2\pi/5$, so
$\Phi_D^5(0)\ge m$. By continuity and monotonicity there is a unique
$d_*\in(0,D]$ with $\Phi_{d_*}^5(0)=m$. Five steps of this opening close up.
From now on $\Phi=\Phi_{d_*}$ and $x_j=\Phi^j(0)$.

One of the five steps is seen under an angle $\psi\in[2\pi/5,\pi]$. From
$|X-Y|^2=(|X|-|Y|)^2+4|X||Y|\sin^2(\psi/2)$ we get $d_*\ge cD>1$. Thus $d_*$
exceeds all norms, and each step is seen under more than $60^\circ$. Each
diagonal of the pentagon is then seen under an angle between $120^\circ$ and
$180^\circ$ and has length at least $\sqrt3\,c\ge3/2>D$. Hence
$d_{m,5}\ge d_*$.

\subsection{The marks and their numbers}

Repeat the same five steps from every vertex. Call the points $\Phi^j(i)$, with
$i\in\Z$ and $0\le j\le4$, \emph{marks}. Since $\Phi^5(i)=i+m$, the map $\Phi$
permutes the marks.

These marks are distinct. Otherwise $\Phi^k(i)=i+t$ for some $1\le k\le4$ and
$t\in\Z$. Applying $\Phi^k$ five times would give $i+km=i+5t$, impossible since
$5\nmid km$. There are thus five marks per edge length. Number them from left
to right by the integers, with $0$ at $V_0$. The vertex $V_i$ has
number $5i$. Now $\Phi$ acts on the numbers as an increasing bijection of $\Z$,
and \emph{an increasing bijection of $\Z$ is a translation}. Five steps from
$V_0$ lead to $V_m$, number $5m$. One step therefore always adds $m$ to the
number of a mark, however unevenly the marks are spaced (Figure~\ref{fig:strip}).
In particular $x_j$ has number $jm$, and
\begin{equation}\label{edge}
 \gamma(x_j)\text{ lies on the edge from }V_{\lfloor jm/5\rfloor}
 \text{ to }V_{\lfloor jm/5\rfloor+1}.
\end{equation}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.43cm,y=.47cm,font=\footnotesize]
 \foreach \i in {0,5,...,30} \draw[ink!45] (\i,.25)--(\i,-7.35);
 \draw[ink,semithick] (0,.25)--(30,.25);
 \foreach \i in {0,...,30} \draw[ink] (\i,.25)--(\i,.5);
 \foreach \i in {0,5,...,30} \draw[ink,thick] (\i,.25)--(\i,.75);
 \foreach \i in {0,1,...,5} \node[above] at (5*\i,.7) {$V_{\i}$};
 \node[above] at (30,.7) {$V_0$};
 \foreach \r in {0,...,5}{
  \draw[ink!20] (0,-\r-1.55)--(30,-\r-1.55);
  \foreach \j in {0,...,4}{
    \pgfmathtruncatemacro\p{mod(5*\r+6*\j,30)}
    \ifnum\j=0
      \node[fill=clay,inner sep=0pt,minimum size=5pt] at (\p,-\r-1.55) {};
    \else
      \fill[sea] (\p,-\r-1.55) circle[radius=2.1pt];
    \fi}}
 \foreach \j in {0,...,4}
   \draw[sea,->,shorten >=3pt,shorten <=3pt] (6*\j,-1.55) to[bend left=20]
     node[midway,above=-1pt,font=\scriptsize,fill=white,inner sep=.8pt] {$+6$} (6*\j+6,-1.55);
\end{tikzpicture}
\caption{The boundary of the hexagon, unrolled, with its 30 marks for $m=6$.
Each row is one optimal pentagon. It starts at a vertex (square) and
each step moves six marks to the right. The drawing shows the order of the
marks, not their true distances.}\label{fig:strip}
\end{figure}

\subsection{No other pentagon does better}

Let $p<p'$ be consecutive marks. Then $\Phi(p)<\Phi(p')$ are consecutive marks
too. We average chords between consecutive marks. Bogdanov~\cite{bogdanov} uses
the corresponding concavity for stars, and Budnitz~\cite[p.~2]{budnitz} averages
chords to show that a walk may start at a vertex. As in
Fischetti's argument for seven chords in the hexagon~\cite{fischetti}, a strict
inequality between marks identifies every case of equality. All
vertices are marks, so $\gamma$ is affine on $[p,p']$ and on
$[\Phi(p),\Phi(p')]$. For $0<\lambda<1$ put
\[
 x=(1-\lambda)p+\lambda p',\qquad y=(1-\lambda)\Phi(p)+\lambda\Phi(p').
\]
The chord $\gamma(y)-\gamma(x)$ is the corresponding average of two vectors of
length $d_*$. These vectors differ. Otherwise both ends would move by the same
vector along oriented edges, hence along the same edge, and $d_*$ would be at
most the length $2\sin h\le1$ of an edge. So the average is strictly shorter
than $d_*$ (Figure~\ref{fig:interpolation}). Moreover $y\le E(x)$, because
$\Phi(p)<E(p)=E(x)$ and no integer lies strictly between $\Phi(p)$ and
$\Phi(p')$. Therefore $\Phi(x)>y$.

Extend the numbering to an increasing function $\nu$ on $\mathbb R$ that is
affine between consecutive marks. We have shown that
$\nu(\Phi(x))\ge\nu(x)+m$, with equality only at marks. Iterating five times
and using $\nu(x+m)=\nu(x)+5m$,
\begin{equation}\label{iterate}
 \Phi^5(x)\ge x+m,\quad\text{with equality if and only if $x$ is a mark.}
\end{equation}

\begin{proof}[End of the proof of Theorem~\ref{structure}]
Take five points of $\Pm$ with separation $d_{m,5}\ge d_*>1$. Push them
radially to the boundary. As in Section~\ref{close}, this shortens no distance,
and strictly lengthens those from any point that moves. By~\eqref{close5} with
$r=d_*$ and~\eqref{iterate} we get $\Phi^5(t_0)=t_0+m$, so $t_0$ is a mark.
Strict monotonicity of $\Phi$ then forces $t_{j+1}=\Phi(t_j)$ for every $j$.
All consecutive distances equal $d_*$, hence $d_{m,5}=d_*$. No point has moved,
since each has a neighbor at distance exactly $d_{m,5}$.

The optima are thus the sets of marks whose numbers, taken modulo $5m$, form
one class modulo $m$. There are $m$ of them. Rotation by one edge adds five to
the numbers and permutes the classes transitively since $5\nmid m$. The vertices
have the numbers divisible by five, and each class modulo $m$ contains exactly
one of these modulo $5m$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1.42,line join=round]
\foreach \x/\lam/\type/\col in {0/0/0/sea,2.44/.5/{1/2}/clay,4.88/1/1/sea}{
 \begin{scope}[shift={(\x,0)}]
  \draw[ink!70] (0:1) \foreach \a in {60,120,...,300} {-- (\a:1)} -- cycle;
  \foreach \i/\a/\b/\p/\q in {0/1/0/.923841/.131912,1/.347682/.866025/.125971/.866025,
    2/-.687014/.542107/-.812986/.323919,3/-.687014/-.542107/-.576159/-.734114,
    4/.347682/-.866025/.5/-.866025}{
     \coordinate (P\i) at ({(1-\lam)*\a+\lam*\p},{(1-\lam)*\b+\lam*\q});
     \fill[\col] (P\i) circle (1.7pt);}
  \draw[\col,thick] (P0)--(P1)--(P2)--(P3)--(P4)--cycle;
  \node[font=\footnotesize] at (0,-1.23) {$\lambda=\type$};
 \end{scope}}
\end{tikzpicture}
\caption{Two consecutive optimal pentagons in the hexagon, with all sides equal
to $d_{6,5}\approx1.08421$. Joining the midpoints of corresponding marks gives
the middle pentagon. Its five sides are shorter, the longest being about
$1.07976$.}\label{fig:interpolation}
\end{figure}

\subsection{A regular pentagon in the dodecagon}\label{clockpentagon}

If the five centers must form a regular pentagon, the largest one in
$\mathcal P_{12}$ gives the value $67.31\%$ of the introduction. Let it have
circumradius $t$, any center and a vertex in the direction $\theta$ from its
center. By the symmetries of the two polygons we may assume
$0\le\theta\le3^\circ$. Consider the edges of $\mathcal P_{12}$ with normals at
$75^\circ$, $-75^\circ$ and $-135^\circ$, with weights $\sqrt3$, $1$ and $1$. The
weighted normals have sum zero, so the center cancels when we add the three
constraints on the vertices in the directions $\theta+72^\circ$,
$\theta-72^\circ$ and $\theta-144^\circ$. We obtain
\[
 t\,(\sqrt3+2\cos6^\circ)\cos(3^\circ-\theta)\le(2+\sqrt3)\cos15^\circ,
 \quad\text{hence}\quad
 t\le\frac{(2+\sqrt3)\cos15^\circ}{(\sqrt3+2\cos6^\circ)\cos3^\circ}
 \approx0.97010 .
\]
Equality holds for $\theta=0$ and the center $(-0.01099,0)$, up to rounding. Put
$d=2ts$ in~\eqref{radius}.

\section{Cubic terms for the four nonzero residues}\label{expansion}

\begin{theorem}\label{cubic}
Write $Z_m=R_{m,5}/\rho_5$. As $m\to\infty$ with fixed nonzero residue
$a=m\bmod5$, put $(\sigma_1,\sigma_2,\sigma_3,\sigma_4)=(7,1,-1,-7)$.
Then
\[
 \frac{d_{m,5}}{D}=1-\frac{8}{25}h^2+\sigma_a \beta h^3+O(h^4),\qquad
 Z_m=1-Ah^2+\frac{\sigma_a \beta}{1+s}h^3+O(h^4),
\]
where $\beta=8\tan(\pi/5)/625$ and $A=(8/25-1/3+s/6)/(1+s)$.
\end{theorem}

\begin{proof}
Let $\theta_j=\frac{2\pi j}5+e_j$ be the polar angles along the optimal
pentagon from a vertex, with $e_0=e_5=0$. All radii are $1+O(h^2)$ and
$d_{m,5}=D+O(h^2)$. The chord formula gives $e_{j+1}-e_j=O(h^2)$ because
each step is seen under an angle $\Delta$ between $60^\circ$ and $120^\circ$,
where the derivative of $2\sin(\Delta/2)$ is at least $1/2$. Thus $e_j=O(h^2)$.
Put $f_j=\{ja/5\}$, $\omega_j=f_j(1-f_j)$ and $K_0=\tfrac12\cot(\pi/5)$.
For $1\le j\le4$ the position of the $j$th point along its edge, measured in
polar angle, is the fraction $f_j+e_j/(2h)$ for small enough $h$. Expanding the
boundary radius gives
\[
 \varrho_j=1-2\omega_j h^2-(1-2f_j)e_jh+O(h^4),
\]
also true at the endpoints. Since $(\varrho_j-\varrho_{j+1})^2=O(h^4)$,
the chord formula yields
\[
 \frac{d_{m,5}}{D}=1+\frac{\varrho_j+\varrho_{j+1}-2}{2}
                  +K_0(e_{j+1}-e_j)+O(h^4).
\]
Average the five equations. The angular terms telescope and
$\sum_{j=0}^4\omega_j=4/5$, giving the quadratic coefficient $-8/25$.
Substitution gives $K_0e_j=E_j h^2/25+O(h^3)$ with
$E_0=0$ and $E_{j+1}-E_j=25(\omega_j+\omega_{j+1})-8$. Averaging again gives the
cubic coefficient $-\sum_{j=1}^4(1-2f_j)E_j/(125K_0)$.

Replacing $a$ by $5-a$ changes $f_j$ into $1-f_j$ for $1\le j\le4$. The
$\omega_j$ and $E_j$ stay the same and the cubic coefficient changes sign.
It remains to compute two cases. The vector $(E_1,\ldots,E_4)$ is
$(-4,-2,2,4)$ for $a=1$ and $(-2,0,0,2)$ for $a=2$, which gives $7\beta$ and
$\beta$. Expand~\eqref{radius} using $\eta_m=c/q$ and $q=1-h^2/3+O(h^4)$ to
obtain $Z_m$.
\end{proof}

Since $1-c\sim h^2/2$, the quadratic term says that the fraction of the height
used by the best pentagon tends to $1-\frac{16}{25}=\frac9{25}$, for all four
residues.

\appendix

\section{The exact order of the four residues}\label{ordering}

\begin{theorem}\label{blocks}
For every integer $k\ge1$,
\[
 \begin{array}{ll}
 R_{5k+4,5}>R_{5k+3,5}>R_{5k+1,5}>R_{5k+2,5} & (1\le k\le7),\\
 R_{5k+3,5}>R_{5k+4,5}>R_{5k+1,5}>R_{5k+2,5} & (k\ge8).
 \end{array}
\]
\end{theorem}

The change is hard to see numerically. In percentage points of the area, put
$\Delta_k=500(R_{5k+4,5}^2-R_{5k+3,5}^2)$. Then
\[
 \Delta_7\approx8.57\cdot10^{-8},\qquad \Delta_8\approx-7.16\cdot10^{-6}.
\]
Theorem~\ref{cubic} explains why the order settles. With $x=\pi/(5k)$, which is
common to the four polygons of a block, it gives
\[
 Z_{5k+a}=1-Ax^2+\left(\frac{2aA}{\pi}+\frac{\sigma_a \beta}{1+s}\right)x^3+O(x^4),
\]
and the four cubic coefficients for $a=1,2,3,4$ are about
$0.07493,0.07372,0.09594,0.09473$. The expansion gives no explicit bound on $k$,
however, and does not locate the change.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.79cm,y=.5cm]
 \foreach \y in {-1,0,1,2,3}{
   \draw[ink!13] (.3,\y)--(12.7,\y);
   \node[left,font=\scriptsize] at (.3,\y) {$\y$};}
 \draw[ink!55] (.3,0)--(12.7,0);
 \foreach \k/\v in {1/2.994,2/3.140,3/2.399,4/1.636,5/.984,6/.447,7/.00294,8/-.367,9/-.678,10/-.942,11/-1.170,12/-1.368}{
   \ifnum\k<8 \def\barink{sea}\else\def\barink{clay}\fi
   \draw[\barink,thick] (\k,0)--(\k,\v);
   \fill[\barink] (\k,\v) circle[radius=2pt];
   \node[font=\scriptsize] at (\k,-2.1) {\k};}
 \node[right,font=\scriptsize] at (12.36,-2.1) {$k$};
\end{tikzpicture}
\caption{The values $100k^3\Delta_k$, where the factor $k^3$ removes the leading
decay. At $k=7$ the value is positive, about $0.003$.}\label{fig:order}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{blocks}]
We reduce the theorem to signs of explicit functions, then check these signs by
interval arithmetic.

\emph{An equation for the optimal separation.} Let $m\ge6$ and $5\nmid m$.
By~\eqref{edge}, the first two steps from $V_0=(1,0)$ end on the edges
$\lfloor jm/5\rfloor$, $j=1,2$. Their outward unit normals $(u_j,v_j)$ have
arguments
\[
 \frac{2\pi j}5+(1-2\{ja/5\})h,\qquad a=m\bmod5 .
\]
By Theorem~\ref{structure} each optimum contains one vertex and there are $m$ of
them, permuted by the rotations. Hence only one contains $V_0$, and it is
symmetric about the first axis, and its second and third steps end at mirror
images separated by $d_{m,5}$. For a trial separation $r$ put
\begin{gather*}
 \ell(r)=\sqrt{r^2-(c-u_1)^2},\\
 Y_1=c(u_1,v_1)+(\ell-v_1)(-v_1,u_1),\qquad
 Y_2=\left(\frac{c-v_2r/2}{u_2},\frac r2\right).
\end{gather*}
The point $Y_1$ is at distance $r$ from $V_0$ on the line of the first edge, and
$Y_2$ is the point at height $r/2$ on the line of the second.
At $r=d_{m,5}$ these are the two points of the optimum. The positive root is
the right one since the distance to $V_0$ increases along the edge. Thus
$F(r)=|Y_1-Y_2|^2-r^2$ vanishes at $r=d_{m,5}$.

\emph{$F$ decreases strictly on $[1,6/5]$.} This interval contains $d_{m,5}$,
since $1<cD\le d_{m,5}\le D<6/5$. For $m\ge6$ the arguments above give
$0\le u_1\le\frac12$, $0\le v_1\le1$, $-1\le u_2<0$ and $0\le v_2\le1$, and
$c\ge\sqrt3/2$. From $(c-u_1)^2\le1-u_1^2$ we get $u_1r\le\ell(r)\le r$. Let $X$
and $Y$ be the coordinates of $Y_1-Y_2$. Then
\[
 X=cu_1+v_1^2-\ell v_1+\frac{c-v_2r/2}{|u_2|}
 \ge(1-r)+\left(\frac{\sqrt3}2-\frac r2\right)>0,
\]
and $X$ does not increase with $r$. Similarly
$Y=(c-u_1)v_1+\ell u_1-\frac r2$ lies in $[-1,1]$. If $r<r'$, then
$\ell(r')^2-\ell(r)^2=r'^2-r^2$ and $\ell(r)+\ell(r')\ge u_1(r+r')$, so
$0\le(\ell(r')-\ell(r))u_1\le r'-r$ and $|Y(r')-Y(r)|\le(r'-r)/2$. Hence
\[
 F(r')-F(r)\le(r'-r)-(r'^2-r^2)<0 .
\]
For $r\in[1,6/5]$ we therefore have $F(r)>0$ exactly when $r<d_{m,5}$, and
$F(r)<0$ exactly when $r>d_{m,5}$. By~\eqref{radius} the radius increases with
the separation, so each sign gives a bound on $R_{m,5}$.

\emph{The blocks $1\le k<200$.} For each of the 796 polygons we take two
rational separations at distance $2\cdot10^{-12}$, check that $F$ is positive
at the first and negative at the second, and compute the corresponding bounds
on $R_{m,5}$. These bounds separate the four radii of each block in the stated
order.

\emph{The blocks $k\ge200$.} Here $0<h<0.00314$. With $x=\pi/(5k)=h/(1-ah/\pi)$,
we prove
\[
 Z_{5k+2}<z(0.0743)<Z_{5k+1}<z(0.0845)<Z_{5k+4}<z(0.0953)<Z_{5k+3},
\]
where $z(\mu)=1-Ax^2+\mu x^3$ depends on $k$ but not on $a$. For each of the six
comparisons, let $r_\mu(h)$ be the separation for which~\eqref{radius} gives the
radius $\rho_5z(\mu)$. It lies in $[1,6/5]$, and the sign of $F(r_\mu(h))$
decides the comparison. Now $F(r_\mu(h))$ is an analytic function of $h$ near
zero. By Theorem~\ref{cubic}, $r_\mu(h)-d_{m,5}=O(h^3)$ along the sequence
$m=5k+a$, and $F$ has a bounded derivative in $r$ there. So the constant, linear
and quadratic coefficients of $F(r_\mu(h))$ vanish exactly. A Taylor polynomial
of degree five with an interval remainder then encloses $F(r_\mu(h))/h^3$ on
$0<h\le0.00314$. The six enclosures, rounded outwards, have the required signs.
\[
\begin{array}{ccc@{\qquad}ccc}
\toprule
 a&\mu&F(r_\mu(h))/h^3&a&\mu&F(r_\mu(h))/h^3\\ \midrule
 2&0.0743&[-0.00924,-0.00633]&1&0.0743&[0.00456,0.00694]\\
 1&0.0845&[-0.10778,-0.10497]&4&0.0845&[0.10943,0.11225]\\
 4&0.0953&[-0.01038,-0.00624]&3&0.0953&[0.00239,0.00703]\\ \bottomrule
\end{array}\qedhere
\]
\end{proof}

The interval computations~\cite{intervals} use integer endpoints in units of
$10^{-24}$ and outward rounding. They were carried out inside Lean~4, whose
kernel evaluated them together with a proof that each operation encloses the
exact real value. The proof uses no other program.

\section*{Statement on AI use and verification}\label{verification}
\begingroup\small
Fabien Stepho directed the investigation and raised the question of arbitrary
$n$. AI agents using Claude Opus 5.6 (Anthropic) and GPT-6.3 Astra (OpenAI)
conjectured the divisibility rule from numerical experiments, developed the results and proofs, wrote the paper and produced the
figures and code. AI agents reviewed the arguments and references, compared the
formal statements with the paper and ran the checks. The author personally reran
the Lean verification. No human verification of the written proofs or of their
translation into Lean is claimed.

Lean~4 with Mathlib proves Proposition~\ref{two}, Theorems~\ref{main}
to~\ref{blocks}, Corollaries~\ref{container} to~\ref{gaps} and
Lemmas~\ref{directions} to~\ref{arc}, starting from closed disks with disjoint
interiors in containers of equal area. Some formal proofs follow a different
route from the printed ones. The figures, the numerical examples in the text and
the interpretation in terms of height are outside the formal proofs. The Lean kernel
and con-ron checked the same proof export. For the corresponding Lean
declarations, see the
\href{https://github.com/fstepho/disk-packing-equal-area-polygons-lean/blob/v1.0.0/PROOFS.md\#proof-map}{proof~map}
in \texttt{DiskPackingEqualAreaPolygons}~v1.0.0.
\par\endgroup

\end{document}